\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,78,108}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\efx}{\ensuremath{\mathrm{EFX}_0}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Mahmoud Fakhry\\
  University of Nevada, Reno\\
  \href{mailto:kfakhry@unr.edu}{\texttt{kfakhry@unr.edu}}}\date{}
\title{\vspace{-2em}Bundle caps and exceptional goods in\\ envy-free allocation up to any good}
\begin{document}
\maketitle
\vspace{-3em}
\begin{abstract}
Consider $k$ agents with arbitrary monotone preferences and $r$ agents who
compare bundles by size subject to personal sets of exceptional goods.
For an integer $b\ge3$, we prove complete EFX for
$bk+(b-1)r-\mathbf 1_{\{b\le r+2\}}\le m\le k+(b+1)r+b$ goods
under an intersection bound on the exception sets. The proof reserves
goods for a matching while improving a partial allocation with bundle
sizes capped at $b$. Consecutive caps yield a quadratic range of
goods when $k=3$ and the remaining agents value bundles by size.
For fixed $b$ the construction uses polynomially many value queries.
All deletion tests include goods of zero marginal value.
\end{abstract}

\section{What can a reserve of goods guarantee?}
Let $G$ be a set of $m$ indivisible goods. An allocation partitions $G$
among $n$ agents, allowing empty parts. Agent $i$ has a real valuation
$v_i$ on subsets of $G$, monotone under inclusion. We require
\[
 v_i(A_i)\ge v_i(A_h\setminus\{g\})
 \quad\text{for all } i,h \text{ and every }g\in A_h. \tag{EFX$_0$}
\]
The same inequalities on disjoint bundles assigned to a subset of the
agents define partial \efx{} among those agents.

For general monotone valuations Cui, Wang and Wei \cite{cui} give
existence through $n+4$ goods. Akrami et al.\ \cite{negative} give
counterexamples starting at $n+5$ for $n\ge3$. Our question is how
much further one can go if some agents can be satisfied by taking
enough goods from a personal list.

Write $I,J$ for disjoint groups of $k,r\ge1$ agents, with $n=k+r$.
Only agents in $J$ face a restriction. For each $j\in J$, fix
$L_j\subseteq G$ and require, for all $X,Y\subseteq G$,
\begin{equation}\label{size}
 |X|\le |Y\setminus L_j|\quad\Longrightarrow\quad v_j(X)\le v_j(Y).
\end{equation}
For example, each good outside $L_j$ may be worth $c_j\ge0$ and
each good inside any amount in $[0,c_j]$, independently, with values
added across goods. With $L_j=\varnothing$, equal sizes give equal
values and any nondecreasing function of size works, including plateaus.

For $k=2$ and empty exception sets, Kumar and Roy
\cite[Theorem 3.3]{kr} already give existence for every $m$.
One can use exact cardinality for the size agents and then transfer
each comparison to their original nondecreasing functions.
The cases of interest here include $k\ge3$ and agents who can
strictly prefer a smaller bundle to a larger one.

\begin{theorem}\label{main}
Fix an integer $b\ge3$, put $d=b-1$ and let $\delta=1$ if $b\le r+2$
and $\delta=0$ otherwise. Suppose
\begin{equation}\label{hall}
 \left|\bigcap_{j\in U}L_j\right|\le d(r-|U|)
 \qquad(\varnothing\ne U\subseteq J).
\end{equation}
Under \eqref{size}, a complete \efx{} allocation exists whenever
\begin{equation}\label{range}
 bk+dr-\delta\le m\le k+(b+1)r+b.
\end{equation}
\end{theorem}

The interval can be empty. For $k=3,b=3$, it consists of $10$ alone
when $r=1$ and runs from $12$ to $14$ when $r=2$. In the latter
case each of the two agents may discount two goods, with disjoint
exception sets. More generally, take disjoint sets $F_j$ of $d$ goods
and let $L_j=\bigcup_{h\ne j}F_h$. Every inequality in \eqref{hall}
is tight. Each $j$ may give value zero to $d(r-1)$ goods and value
one to the others.

\section{Completing a partial allocation}
For bundles $(A_i)_{i\in I}$ write $P=G\setminus\bigcup_i A_i$,
$s=|P|$. Call $X$ \emph{safe} if $v_i(X)\le v_i(A_i)$ for every
$i\in I$. Otherwise some agent \emph{wants} $X$.

\begin{lemma}\label{finish}
Suppose the $I$ bundles satisfy \efx{}, $s\ge dr$, and
$q=\lfloor s/r\rfloor$. If each $|A_i|\le q+1$ and every subset of
$P$ of size strictly below $s/r$ is safe, the allocation extends to
complete \efx{} under \eqref{size} and \eqref{hall}.
\end{lemma}
\begin{proof}
Give each $j$ exactly $q$ slots adjacent to the goods in $P\setminus L_j$.
Any nonempty collection of slots belonging to the agents in $U$ sees
at least
\[
 s-\left|\bigcap_{j\in U}L_j\right|\ge qr-d(r-|U|)\ge q|U|
\]
goods. Hall's marriage theorem fills the slots. Give the remaining
$s-qr$ goods to distinct agents of $J$. Each $j$ now has at least
$q$ nonexceptional goods. Every deletion leaves at most $q$ goods,
so \eqref{size} settles all comparisons by $J$. Deleting from a
$J$ bundle leaves at most $\lceil s/r\rceil-1<s/r$ goods from the
pool, settling the remaining comparisons by $I$.
\end{proof}

For $m\ge dr$, condition \eqref{hall} is also necessary for this matching
guarantee on \emph{every} pool of size $dr$. If it fails, include
$d(r-|U|)+1$ common exceptions in such a pool. Fewer than $d|U|$
goods remain available to $U$. A particular allocation may still
satisfy \efx{} when this matching guarantee fails.

\section{Maintaining the reserve}
We use the minimal envied set operation of Chaudhury et al.\
\cite{charity}. Inside any wanted set choose an inclusion-minimal
subset wanted by someone in $I$. Every one-good deletion from that
subset is safe for all of $I$. The choice of the recipient comes
\emph{after} minimization over all agents.

\begin{proof}[Proof of Theorem~\ref{main}]
Consider partial \efx{} allocations to $I$ with
$1\le |A_i|\le b$ and $s\ge dr$. Distinct singletons suffice initially
by \eqref{range}. Maximize $\sum_{i\in I}v_i(A_i)$ and then the number
of assigned goods. Finiteness gives a maximizer.

\paragraph{Small subsets of the pool.}
For each $i$ we have
\begin{equation}\label{reserve}
 s+|A_i|\ge m-b(k-1)\ge dr+b-\delta.
\end{equation}
Suppose $X\subseteq P$, $|X|\le b$, $r|X|<s$ and $X$ is wanted.
Give a minimal wanted subset $Y\subseteq X$ to a wanter $i$ and
return $A_i$ to the pool. Monotonicity makes $Y$ nonempty. The new
deletions are safe and no utility decreases. The new pool has size
$s+|A_i|-|Y|$, at least $dr$ by \eqref{reserve} unless
$\delta=1$ and $|Y|=b$. Then $s\ge br+1$, so this size is at least
$dr+r+2-b\ge dr$. The strict improvement contradicts maximality.

If $s\le(b+1)r$, Lemma~\ref{finish} now applies since $q\ge b-1$
and every set smaller than $s/r$ has size at most $b$.

\paragraph{A large pool.}
Suppose $s>(b+1)r$. The two bounds in \eqref{range} give
$2k\le(b-1)k\le2r+b+1$, hence $k\le s$. Choose distinct
$g_i\in P$ for all $i\in I$ and consider $A_i\cup\{g_i\}$.
Call an enlargement blocked if one of its deletions is wanted.

If all are blocked, choose within one wanted deletion per holder $i$
a minimal wanted subset $Y_i$. These sets are disjoint,
$1\le|Y_i|\le|A_i|$, and every deletion from each is safe. Draw an
edge from one wanter of $Y_i$ to $i$. Each vertex has indegree one,
so there is a directed cycle, possibly a loop. Give each cycle agent
the set indexed by its successor, releasing unused goods. Every
cycle agent strictly improves, every other bundle stays fixed, and
the pool does not shrink. This contradicts maximality.

An unblocked enlargement preserves \efx{} by monotonicity.
If its holder had fewer than $b$ goods we could implement it,
preserving the reserve and increasing the assigned count. Thus the
holder has $b$ goods. Consequently
\[
 (b+1)r<s\le m-(k-1)-b\le(b+1)r+1.
\]
Implement this last enlargement, allowing size $b+1$. The remaining
pool has size $(b+1)r$. All its subsets of size at most $b$ were
safe before the grant and remain safe. Apply Lemma~\ref{finish}.
\end{proof}

\section{Joining intervals}
\begin{corollary}\label{join}
Assume \eqref{hall} with coefficient $2$ in place of $d$.
If $3\le B\le r+2$ and $(B-1)(k-1)\le r+2$, complete \efx{}
exists for
\[
 3k+2r-1\le m\le n+B(r+1).
\]
\end{corollary}
\begin{proof}
For $3\le b\le B$ the lower and upper endpoints are
$D_b=bk+(b-1)r-1$ and $H_b=n+b(r+1)$. The first interval is
nonempty since $2(k-1)\le r+2$. For $4\le b\le B$,
$D_b-H_{b-1}=(b-1)(k-1)-r-1\le1$. The same exception sets
satisfy \eqref{hall} throughout.
\end{proof}

\begin{proposition}\label{bridge}
Under the hypotheses of Corollary~\ref{join}, the lower endpoint
can be reduced to $k+2r$. With empty exception sets the guarantee
extends to every $m\le n+B(r+1)$.
\end{proposition}
\begin{proof}
Use cap two with reserve $2r$ for $k+2r\le m\le k+3r+2$.
Start with singletons and choose the same maximizer. A wanted pool
singleton can replace any nonempty bundle without shrinking the pool.
A wanted pair with $2r<s$ can cost at most one pool good. Thus all
pool sets of size at most two and strictly below $s/r$ are safe.
For $s\le3r$ use Lemma~\ref{finish} with $d=2$. Otherwise
$2k\le r+4$ gives $k\le s$, so the same cycle argument gives an
unblocked enlargement of a two-good bundle. Then
$3r<s\le m-(k-1)-2\le3r+1$. Grant the extra good and use the
lemma on the remaining $3r$ goods. This interval reaches the next
one since $3k+2r-1\le k+3r+3$.

With empty exceptions use separate singletons and empty bundles for
$m\le n$. For $n<m<k+2r$, let $I$ take favorite remaining singletons
in sequence. Split the rest among $J$ into ones and twos. Each $I$
agent had every good in those pairs available, and each $J$ agent
has at least one good. These suffice for all deletion tests.
\end{proof}

In particular, for three arbitrary monotone agents and $r\ge4$
size agents take $B=1+\lfloor(r+2)/2\rfloor$. The upper endpoint
is $r+3+B(r+1)$. The guarantee grows quadratically in $r$.
The proof uses a growing cap here, which matters for running time.

\section{Finding an allocation}
Assume exact value queries, explicit exception sets and the hypotheses
of Theorem~\ref{main} as promises. One can avoid global maximization.
Maintain the capped partial allocation and reserve, starting with
singletons. In each iteration use the following rules.
\begin{enumerate}
\item If $s\le(b+1)r$, try the matching and extra goods of
Lemma~\ref{finish}. Test just the deletions from the proposed $J$
bundles against the current $I$ utilities. On success finish.
On failure take a minimal wanted subset of a violating deletion,
perform the strict replacement of \eqref{reserve}, and repeat.
\item Otherwise test the distinct enlargements in the proof.
If all are blocked, implement a cycle and repeat. If an unblocked
enlargement below the cap is possible, append the good and repeat.
\item In the remaining case set aside the spare for an unblocked
cap-sized holder. The residual pool has $(b+1)r$ goods. Try matching
and test the proposed $J$ deletions against the \emph{old} utilities.
A failure gives a wanted subset of the original pool of size at most
$b$ and hence strictly below $s/r$. Perform the strict replacement
in the old state and repeat. On success commit both the grant and
the matching. The grant only increases the holder's utility weakly.
\end{enumerate}
When minimizing a wanted set, try deleting each good once, keeping a
deletion if someone still wants the remainder. A rejected deletion
cannot become feasible later by monotonicity. This costs $O(kb)$
queries per proposal. Each iteration uses $O(km+k^2(b+1))$ queries
and polynomial additional work, including bipartite matching.

Set $N_b=\sum_{h=1}^b\binom mh$. Each agent's utility is nondecreasing
and takes at most $N_b$ distinct values before termination. There are
at most $k(N_b-1)$ strict iterations and at most $m$ indifferent
appends in each intervening, initial or final run. Thus fixed $b$
gives a polynomial query bound. For integer utilities in $[0,V]$,
$kV$ also bounds strict iterations, giving a pseudo-polynomial bound
for variable $b$.

\paragraph{Verification and provenance.}
Lean formalizations of \href{https://prove2.me/theorems/d16cbc80-bd67-56a6-8bbe-36569fde272c}{Theorem~\ref{main}} and \href{https://prove2.me/theorems/f976f8ee-f1f5-5958-abc7-214ac61e8b40}{Corollary~\ref{join}} were verified as proven using \texttt{Prove2Me}.
Proposition~\ref{bridge} and the algorithmic
analysis have paper proofs only. OpenAI language models were used
extensively in developing the arguments, formalizing them and drafting
the manuscript.

\end{document}